\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Reed-Muller Codes for Block Decoding and Privacy Amplification with Quantum Side Information},
  pdfauthor={Guy Zyskind},pdfsubject={Quantum information theory and coding}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\RM}{\operatorname{RM}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\title{\bfseries\fontsize{17}{20}\selectfont Reed--Muller Codes for Block Decoding and\\Privacy Amplification with Quantum Side Information}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Do Reed--Muller codes attain capacity with vanishing block error on
binary-input symmetric classical--quantum channels? We prove this for
every fixed finite-dimensional memoryless channel, including mixed
noncommuting outputs. At any fixed positive gap below capacity, the
maximum error of the pretty-good measurement at length $N=2^m$ is at
most $\exp(-2^{\Omega(\sqrt m)})$. Mandal and Pfister established a
bit-error guarantee. We control the low-degree part of a positive
estimation error operator, then resolve a short-radius list using
outputs set aside before the first measurement.

The same bound holds in trace norm for extracting uniform bits from
any independent and identically distributed binary source with quantum
side information, at all rates below the conditional entropy. The
extractor is a fixed Reed--Muller matrix. We give an exact Gram matrix
identification and amplify the initial error estimate on parallel
slices. Nested codes with shaped amplitudes attain the coherent
information of any prescribed qubit input without entanglement assistance.
For general finite input alphabets we give a multilevel construction
with a separate initialization step.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed the search for open questions that could be
addressed using the earlier Reed--Muller hashing work. He asked for
a solution at the level of the original channel problem, for extensions
of the argument to its natural scope, and for adversarial checks of
the proofs.

OpenAI's Codex (GPT-6) developed the weighted fourth-moment estimate
and the decoding argument. It derived the matrix form of the dual
source, extended the slice proof and developed the quantum coding
applications. It wrote the paper, finite checks and Lean lemmas.
Separate model passes reviewed the mathematical arguments. The scope
of machine checking is specified in Appendix~\ref{sec:check}.

\clearpage
\pagenumbering{arabic}
\section{Introduction}
Can one recover an entire Reed--Muller word from quantum outputs when
the rate is below capacity? A small error on any one specified bit
leaves two obstacles. The best measurements for different bits
may be incompatible, and even the sum of their errors may diverge.
Mandal and Pfister~\cite[Theorem 22 and Section IX]{MP} obtained bit
error $\exp(-\Omega(\sqrt{\log N}))$ and posed the block problem.
The classical result of Abbe and Sandon~\cite{AS} and the pure-state
consequence of Bernoulli extraction~\cite[Corollary 5.2]{Z} do not
cover two general mixed states.

Write $C_{m,r}=\RM(r,m)$ for evaluations of multilinear polynomials
of degree at most $r$ on $\F_2^m$. Its length is $N=2^m$ and its
dimension $k=\sum_{i=0}^r\binom mi$. Include the zero code at $r=-1$.
Let $H$ have as rows the monomial evaluations, ordered by degree.
All entropies and logarithms are in bits. All one-letter systems are
finite dimensional and fixed as $m$ grows. We write
$\mathcal E_m$ for a bound of the form $\exp(-2^{c\sqrt m})$ with
some $c>0$ for all sufficiently large $m$. The constant can decrease
at each occurrence. This convention absorbs fixed positive powers
and polynomial factors in $N$.

\begin{theorem}[Block decoding]\label{t:block}
Suppose that $W(x)=U^x\rho U^x$ for a unitary involution $U$ and
$x\in\F_2$. If
\[
 \limsup_m k/N < C(W)=S((\rho+U\rho U)/2)-S(\rho),
\]
the pretty-good measurement of the uniform code on $W^{\otimes N}$
has maximum word error at most $\mathcal E_m$.
\end{theorem}
The uniform input maximizes the Holevo information by symmetry and
concavity. The formula is the memoryless classical capacity with
classical inputs. The converse also follows by subadditivity of output
entropy, data processing and Fano's inequality. The binomial point
masses are $O(m^{-1/2})$, so the available rates approach every
number in $[0,1]$.

\begin{theorem}[Extraction]\label{t:source}
Let $\omega_{XE}$ be any binary classical--quantum source, with
subnormalized states $\sigma_0,\sigma_1$ on $E$ and
$\sigma=\sigma_0+\sigma_1$. If $\limsup_m k/N<H(X|E)$, then for
$N$ independent copies and $Y=HX^N$,
\[
 \norm{\omega_{YE^N}-U_k\otimes\sigma^{\otimes N}}_1\le\mathcal E_m,
 \qquad k-H(Y|E^N)\le\mathcal E_m ,
\]
where $U_k$ denotes $k$ uniform classical bits. The norm is the full
trace norm.
\end{theorem}
Since $Y$ is a function of $X^N$, the chain rule and nonnegativity
of conditional entropy for classical labels give the converse.
The map uses $O(N\log N)$ binary additions by applying the two-point
subset sum transform along each coordinate and retaining the desired
rows. A change of basis on the rows leaves the guarantees unchanged.

\pa{Proof outline}
We follow the mean-square approach of~\cite{RP,MP}. On the all-zero
word the error of a covariant estimator is a positive operator $R$.
Positivity lets us pay for the low-degree part of $R$ with a power
strictly greater than one of the risk. Hyperplane averaging then
drives the bit error below the scale needed for a small-weight count.
One measurement places the word in a Hamming ball, and untouched
outputs distinguish the candidates. This first bound is weaker than
Theorem~\ref{t:block}. We pass to extraction using the duality
of channels and codes~\cite{Renes,Reng}. In this representation the
signed projections of~\cite{Z} act by ordinary translations of the
classical register even in the presence of quantum memory. This proves
the stronger bound in both directions.

\pa{Quantum transmission}
Sections~\ref{s:quantum} and~\ref{s:chain} use the two theorems for
information reconciliation and privacy amplification, following the
coding principles in~\cite{RR,Dev}. At the maximally mixed qubit input
the code is a nested Reed--Muller CSS code with chosen signs. For
general input spectra we shape the amplitudes. The hashing rate for
Pauli channels was already attained using Reed--Muller codes
in~\cite{AASU}. Our qubit result allows an arbitrary output channel.
The further multilevel extension gives a structure theorem at
regularized rates. It uses a fixed auxiliary inner code when the
binary levels have conflicting requirements. None of these arguments
bounds the cost of a collective decoder.

\section{Estimating a missing bit}
Suppose the hypothesis of Theorem~\ref{t:block} holds. Ignore zero
codes and choose small constants $\theta,\eta>0$ so the rate still has
a fixed gap below capacity for the channel
\[
 V(x)=\nu_x=(1-\theta)((1-\eta)W(x)+\eta I/q)
       \oplus\theta\ket{\perp}\bra{\perp},
\]
where $q$ is the output dimension. This uses continuity. Extend the
flip by the identity on the flag. The states are full rank. Independently
at each site reserve the original output with probability $\theta$
and pass a flag in its place. Depolarize the other sites as indicated.
The reserved outputs are available later.

For uniform $X$ in $C_{d,r}$ with $r$ fixed while $d$ varies, put
\[
 a_d=\min_{M=M^*}\E_X\Tr\nu_{X_{\ne0}}
       \big((-1)^{X_0}I-M\big)^2 .
\]
Here $0$ denotes the origin of the evaluation space and a string
subscript means a tensor product. Clipping the spectrum to $[-1,1]$
can only decrease the loss for either sign. A minimizing contraction
exists. Average over translations by codewords $c$, conjugating by
the flips on $c_{\ne0}$ and multiplying by $(-1)^{c_0}$. Convexity
of the risk and invariance give a covariant minimizer, with equal
risk on every word. Write
\[
 \tau=\nu_0^{\otimes(2^d-1)},\qquad R=I-M,\qquad
 \langle A,B\rangle_\tau=\Tr\tau A^*B.
\]
Then $R\ge0$, and differentiating the unconstrained risk at $M$ along
$tM$ gives $\Tr\tau M=\Tr\tau M^2$. Thus
\begin{equation}\label{e:moment}
 \Tr\tau R=\Tr\tau R^2=a_d .
\end{equation}

\begin{lemma}\label{l:gap}
If the rate in dimension $d$ is at most $C(V)-\delta$, then
$a_d\le1-(2^\delta-1)^2$.
\end{lemma}
\begin{proof}
Here is the entropy argument behind the starting gap in~\cite{MP}.
For the full output $Y$, conditional independence and uniform bits give
\[
 \dim C_{d,r}\ge I(X;Y)
 =\sum_i\big(C(V)-I(Y_i;Y_{<i})\big).
\]
Since $Y_i$ can be prepared from $X_i$ independently of $Y_{\ne i}$,
$I(Y_i;Y_{<i})\le I(X_i;Y_{\ne i})$. The latter is constant by
transitivity, so $H(X_0|Y_{\ne0})\le1-\delta$.
Let $A_0,A_1$ be the two conditional states on the remaining sites
weighted by $1/2$. Optimal guessing succeeds with probability
$p=\Tr Z$, where $Z=A_1+(A_0-A_1)_+$, by the projection on the
positive part. The joint state $\omega$ obeys $\omega\le I\otimes Z$.
Monotonicity of the matrix logarithm implies
\[
 0\ge\Tr\omega(\log\omega-\log(I\otimes Z))
 =-H(X_0|Y_{\ne0})+D(\omega_{Y_{\ne0}}\|Z/p)-\log p .
\]
Consequently $p\ge2^{\delta-1}$. Scaling the guessed sign by $2p-1$
gives risk $1-(2p-1)^2$.
\end{proof}

\section{A degree bound for the error operator}
Let $\tau=\nu^{\otimes n}$ for a fixed full-rank state of dimension
$h$. Choose a one-site complex orthonormal matrix basis for
$\langle\cdot,\cdot\rangle_\nu$ starting with $I$. Every other
element has weighted trace zero. Tensor the basis and define degree
by the number of nonidentity sites. Write $P_{\le D}$ for orthogonal
projection on the terms of degree at most $D$.

\begin{lemma}\label{l:low}
For some $K$ depending only on the one-site state and basis, any
$R\ge0$ with $\Tr\tau R=\Tr\tau R^2=a$ satisfies
$\norm{P_{\le D}R}_\tau^2\le K^D a^{3/2}$.
\end{lemma}
\begin{proof}
Take any $A$ of degree at most $D$ with $\norm A_\tau=1$. Pairing
$R^{1/2}A$ with $R^{1/2}$, and then using cyclicity and a second
Cauchy--Schwarz inequality, gives
\[
 |\Tr\tau A^*R|^2\le a\Tr\tau A^*RA
 =a\langle A\tau A^*\tau^{-1},R\rangle_\tau
 \le a^{3/2}\norm{A\tau A^*\tau^{-1}}_\tau .
\]
The squared norm on the right is
\[
 \Tr\tau\,(\tau^{-1}A\tau)A^* A(\tau A^*\tau^{-1}).
\]
For each support $S$ let $b_S$ be the sum of absolute coefficients
of $A$ with that support. There are at most $h^{2D}$ terms per
support, giving $\sum_S b_S^2\le h^{2D}$. Bound the operator norms
of all one-site basis elements $B$ and their transforms
$B^*,\nu^{-1}B\nu,\nu B^*\nu^{-1}$ by $L\ge1$. Each transform
preserves centering. In the fourfold expansion any site occurring
exactly once forces its trace factor to vanish. Otherwise the product
of the local traces has absolute value at most $L^{4D}$.

Let independent $\xi_i$ equal $2$ with probability $1/5$ and $-1/2$
otherwise. Their first four moments are $0,1,3/2,13/4$. Each tuple
of supports surviving the preceding test has scalar moment at least
one. Therefore
\[
 \norm{A\tau A^*\tau^{-1}}_\tau^2
 \le L^{4D}\E\left(\sum_S b_S\prod_{i\in S}\xi_i\right)^4 .
\]
Direct expansion gives $\E(u+\xi v)^4\le(u^2+5v^2)^2$ for real
$u,v$. Conditioning on the other variables and using the $L_2$
triangle inequality gives
$\norm{u+\xi v}_4^2\le\norm u_4^2+5\norm v_4^2$
for real polynomials in those variables. Iterating bounds the square
root of the fourth moment by $\sum_S5^{|S|}b_S^2\le5^Dh^{2D}$.
Take $K=5h^2L^2$ and the supremum over $A$.
\end{proof}

\begin{lemma}\label{l:risk}
Writing $B_m=\sqrt m\log m$, we have $a_m\le2^{-\gamma B_m}$ for
some $\gamma>0$.
\end{lemma}
\begin{proof}
Embed a covariant estimator for dimension $d-1$ on each linear
hyperplane through the origin in dimension $d$. Restriction maps
onto the smaller code by choosing coordinates and extending the
polynomial. Each estimator is covariant for the larger code. Average
the observables before measuring. In the expansion of its error at
zero a coefficient with support $S$ receives contributions only from
hyperplanes containing $S$. Cauchy--Schwarz bounds its squared
modulus by the mean squared modulus times
\[
 \frac{2^{d-\dim\operatorname{span}(S)}-1}{2^d-1}
 \le 2^{-\dim\operatorname{span}(S)} .
\]
For nonempty $S$ this is at most $1/2$. For $|S|>D$ the span has
at least $D+2$ points including zero. The constant coefficient is
$a=a_{d-1}$ by~\eqref{e:moment}. Parseval, first isolating the
constant and then applying Lemma~\ref{l:low} on the smaller code, gives
\[
 a_d\le (a+a^2)/2,\qquad a_d\le K^D a^{3/2}+a/(D+2).
\]
For sufficiently small $b>0$ the rate stays below $C(V)-\delta$
on $m-2\ell\le d\le m$ with $\ell=\lfloor b\sqrt m\rfloor$.
Indeed each step changes it by $O(m^{-1/2})$ from the binomial
point-mass bound. Lemma~\ref{l:gap} and $\ell$ steps of the first
recursion give $a_{m-\ell}\le\exp(-c\sqrt m)$ for some $c>0$.
The risks cannot increase. With $D=\lfloor m^{1/4}\rfloor$ each
remaining step contracts by at most
$K^D\exp(-c\sqrt m/2)+1/(D+2)\le m^{-1/5}$ for large $m$,
as claimed.
\end{proof}

\section{A first block estimate}

\begin{lemma}[Small weights {\cite[Lemma 3.1]{Z}}]\label{l:weights}
For $r\le m/2+O(\sqrt m)$, fixed $\lambda>0$ and $0\le z<1$,
\[
 \sum_{\substack{c\in C_{m,r}\\0<\wt(c)\le2^{m-\lambda B_m}}}
 z^{\wt(c)}\le\exp(-2^{\Omega(m)}).
\]
\end{lemma}
\begin{proof}
We recall the derivative count~\cite{KLP,SS,AS,Z} to specify the
scale. Nonzero words have weight at least $2^{m-r}$ by induction
on the decomposition $f=f_0+x_m f_1$. If $f_1\ne0$, each point of
its support contributes at least once, and otherwise weight doubles.
Group the weights in $(2^{m-j-1},2^{m-j}]$. Here
$\lambda B_m-1\le j\le r$. Put $l=j-2$. At each fixed point the
$l$-fold binary derivative in independent uniform directions equals
$f$ with probability at least $3/4$. Indeed it is the sum of the
$2^l$ translates indexed by subsets of the directions, and every
nonempty subset sum is uniform. An odd number $O(m)$ of independent
derivatives suffices for their majority to recover $f$ everywhere by
a Chernoff bound and union bound.

A derivative with dependent directions vanishes by pairing equal
translates. Otherwise it has degree at most $r-l$ and is invariant
along their span. Choose quotient coordinates given the directions.
The binary logarithm of the number of possible majorities is at most
\[
 O(m)\left(1+ml+\sum_{i=0}^{r-l}\binom{m-l}{i}\right)
 =o(2^{m-j})
\]
uniformly in $j$. Here $m-2r+l\ge l/2$ eventually, and the
binomial sum is at most $2^{m-l}\exp(-\Omega(l^2/m))$ with
$l^2/m=\Omega((\log m)^2)$. Each group contributes at most
$\exp(-\Omega(2^{m-j}))$ and $m-j\ge m/3$ for large $m$.
\end{proof}

\begin{lemma}\label{l:first}
Under the rate hypothesis of Theorem~\ref{t:block} the pretty-good
measurement has maximum word error $\le2^{-\gamma' B_m}$ for some
$\gamma'>0$.
\end{lemma}
\begin{proof}
For weighted states $A_x$ summing to $T$, the pretty-good effects are
$T^{-1/2}A_xT^{-1/2}$ on the support of $T$, with any completion
off that support. Their success is at least the square of optimal
success~\cite{BK}. Indeed, for competing effects $E_x$, Hilbert--Schmidt
Cauchy--Schwarz gives
\[
 \left(\sum_x\Tr A_x E_x\right)^2\le
 \sum_x\Tr (T^{-1/4}A_x T^{-1/4})^2
 \ \sum_x\Tr(T^{1/4} E_x T^{1/4})^2 .
\]
The first sum is pretty-good success. Each $D_x=T^{1/4}E_xT^{1/4}$
lies between zero and $T^{1/2}$, so the second sum is at most
$\sum_x\Tr D_x T^{1/2}=1$.

Apply this measurement to the uniform ensemble for $V$. Summing
the effects by the value of a bit gives the pretty-good effects for
that bit. The sign of the estimator in Lemma~\ref{l:risk} errs with
probability at most $a_m$ since a wrong sign incurs unit loss or
more. Thus one word outcome $\widehat X$ satisfies
$\E d_H(X,\widehat X)\le2Na_m$ by transitivity and the comparison
above. Except with probability $2^{1-\gamma B_m/2}$ the true word
lies in the list within radius $s=\lfloor N2^{-\gamma B_m/2}\rfloor$
of $\widehat X$.

Measure each reserved output by a fixed binary measurement giving
distinct laws $p_0,p_1$ on $W(0),W(1)$. Such a measurement exists
since $C(W)>0$. Its affinity $z=\sum_y\sqrt{p_0(y)p_1(y)}$ is less
than one. Choose a maximum-likelihood word in the list using only
these observations. For the true word $x$ and fixed reserved set
$J$ the reserved state is independent of the first measurement.
The chance that $x+c$ ties or beats $x$ is at most
$z^{|\operatorname{supp}(c)\cap J|}$ by summing the geometric
mean of the two likelihoods. Sum over \emph{all} differences of
weight at most $2s$ before averaging over $J$, since the list
depends on $J$. Total error is at most
\[
 2^{1-\gamma B_m/2}
 +\sum_{\substack{c\in C_{m,r}\\0<\wt(c)\le2s}}
 (1-\theta+\theta z)^{\wt(c)} .
\]
The rate stays bounded away from one, implying
$r\le m/2+O(\sqrt m)$ by the binomial tail bound. Apply
Lemma~\ref{l:weights}. This constructs a measurement on the original
outputs. The pretty-good measurement on those outputs has at most
twice its average error and equal error on every word by covariance.
\end{proof}

\section{A matrix representation of the dual source}
We give the finite-length comparison in both directions. Write
$\rho=AA^*$ and $\Pi_x=(I+(-1)^xU)/2$. Define
$\sigma_x=A^*\Pi_x A$. Then
\begin{equation}\label{e:duality}
 H(X|E)=S(\sigma_0\oplus\sigma_1)-S(A^*A)
 =S((\rho+U\rho U)/2)-S(\rho).
\end{equation}
Indeed $\Pi_x AA^*\Pi_x$ and $A^*\Pi_x A$ have the same nonzero
eigenvalues. Conversely, from any subnormalized pair of total trace
one take $A$ to be the vertical stack of $\sqrt{\sigma_0}$ and
$\sqrt{\sigma_1}$ and $U=I\oplus(-I)$. This convention uses
the conjugate space for the purifying register.

\begin{lemma}\label{l:gram}
For any full row rank binary $k$ by $N$ matrix $H$, let $p$ be
the pretty-good error of the uniform row code on $W$. For its dual
source let $d=\norm{\omega_{HX^N E^N}-U_k\otimes\sigma^{\otimes N}}_1$.
Then $p\le d\le2\sqrt p+p$.
\end{lemma}
\begin{proof}
Form the block row $L=[L_w]_{w\in\F_2^k}$ where
$L_w=2^{-k/2}(\bigotimes_i U^{(wH)_i})A^{\otimes N}$.
Let $G=L^*L$, let $\Delta$ delete off-diagonal blocks, and put
$D=\Delta G=2^{-k} I\otimes\sigma^{\otimes N}$. Now
\[
 G_{w,v}=2^{-k}\bigotimes_i
  (\sigma_0+(-1)^{((w+v)H)_i}\sigma_1).
\]
Expanding the product gives one term for each $x$ with character
$(-1)^{(w+v)\cdot Hx}$. Walsh conjugation on the block index sends
$G$ to the block diagonal state with block $y$ equal to
$\sum_{Hx=y}\bigotimes_i\sigma_{x_i}$, leaving $D$ invariant.
Thus $d=\norm{G-D}_1$.

The probability of sending $w$ and decoding $v$ is the squared
Hilbert--Schmidt norm of block $(v,w)$ of $L^*(LL^*)^{-1/2}L=\sqrt G$
by singular value decomposition. With $T=\Delta\sqrt G$,
\[
 p=\norm{\sqrt G-T}_2^2\le\norm{\sqrt G-\sqrt D}_2^2\le d .
\]
For the last inequality put $A'=\sqrt G$, $B'=\sqrt D$,
$Z=A'-B'$. Pair $G-D=A'Z+ZB'$ with $\operatorname{sign}Z$ to get
$\Tr |Z|(A'+B')\ge\Tr Z^2$, by evaluating diagonals in an eigenbasis
of $Z$. Conversely, trace Hölder applied to
$G-T^2=\sqrt G(\sqrt G-T)+(\sqrt G-T)T$ gives norm at most $2\sqrt p$.
The diagonal blocks of $D-T^2$ are sums of positive products of
off-diagonal blocks with their adjoints and have total trace $p$.
The triangle inequality proves the claim.
\end{proof}

\section{Amplification on affine slices}
\begin{proof}[Proof of Theorems~\ref{t:source} and~\ref{t:block}]
Use~\eqref{e:duality} and the channel associated with the given
source. Put $t=\lfloor b\sqrt m\rfloor$ for a sufficiently small
$b>0$ that the rate in dimension $m-t$ still has a fixed gap.
By Lemmas~\ref{l:first} and~\ref{l:gram} the trace defect for this
smaller dimension is at most $\eps=2^{-\beta B_m}$ for some $\beta>0$.

View the syndrome state $P$ as a function of $y\in\F_2^k$ taking
matrix values with norm $\sum_y\norm{P(y)}_1$. Convolve functions
on distinct registers by summing their tensor products over additive
decompositions of $y$, retaining the registers in a fixed order.
The norm is submultiplicative by the triangle inequality and
multiplicativity on tensor products. Scalar convolution acts on
the classical register alone.

Fix $t$ of the $m$ coordinates specifying an evaluation point.
Their values partition the positions into $B=2^t$ slices $S$.
Write $P_S$ for the syndrome contribution of slice $S$ with its own
side register, $V_S$ for the span of the columns on $S$ and $U_S$
for its uniform law. Then
\[
 P=\mathop{\ast}_S P_S,\qquad
 \norm{P_S-U_S\otimes\sigma^{\otimes |S|}}_1\le\eps .
\]
Indeed restriction gives exactly the smaller row code, so the
smaller syndrome embeds isomorphically onto $V_S$.

The commuting contractions $E_S$ given by convolution with $U_S$
have multiplier one on characters whose words vanish on $S$ and
zero otherwise. With $a=\lfloor2^{t/2}\rfloor$, put
\[
 T=\sum_{|J|\le a}\prod_{S\in J}(I-E_S)\prod_{S\notin J}E_S ,
\]
where $J$ runs over sets of slices. The only surviving characters
are those whose words meet at most $a$ slices. As in~\cite{Z},
\[
 \norm T_{1\to1}\le\sum_{j\le a}\binom Bj2^j\le3(2B)^a=:M,\qquad
 \norm{(I-T)P}_1\le\sum_{j>a}\binom Bj\eps^j\le3(B\eps)^{a+1}.
\]
For the second bound, expand the complementary sum and move each
operator to its own convolution factor. There
$E_SP_S=U_S\otimes\sigma^{\otimes |S|}$, so each selected difference
costs at most $\eps$. Both estimates use $(1+1/B)^B<3$ and the
second uses $B\eps<1$. No disjointness of the column spans is needed.

Choose $s=\lfloor\alpha\log m\rfloor$ disjoint blocks of $t$
coordinate indices with $\alpha b<\beta/8$. For their operators let
$Q=T_1\cdots T_s$. Expanding $I-Q$ as a sum of
$T_1\cdots T_{i-1}(I-T_i)$ applies the error bound to the original
$P$ each time. Thus
\[
 \norm{P-QP}_1\le3s M^s(B\eps)^{a+1}\le\mathcal E_m ,
\]
since $\log M\le2at$, $\log(B\eps)\le-\beta B_m/2$ eventually
and $a=2^{\Omega(\sqrt m)}$.

Each retained word has weight at most $a^s2^{m-st}\le
2^{m-\lambda B_m}$ for some $\lambda>0$ by the disjointness of the
coordinate blocks. Its unnormalized Fourier coefficient is a tensor
product of $\sigma$ and $\sigma_0-\sigma_1$ with trace norm
$z^{\wt(c)}$, $z=\norm{\sigma_0-\sigma_1}_1<1$. Equality $z=1$
would give perfect discrimination and zero conditional entropy.
The constant coefficient is $\sigma^{\otimes N}$. Each inverse
character has scalar $\ell_1$ norm one with our normalization.
Fourier inversion and Lemma~\ref{l:weights} now bound
$\norm{QP-U_k\otimes\sigma^{\otimes N}}_1$ by
$\exp(-2^{\Omega(m)})$. This proves the trace bound. Entropy
continuity gives the entropy bound since the log dimension is
$O(N)$ and the two environment marginals coincide. Applying the
other direction of Lemma~\ref{l:gram} and covariance proves the
block theorem.
\end{proof}

\section{From a syndrome to a quantum code}\label{s:quantum}

\begin{corollary}[Reconciliation]\label{c:reconcile}
For any binary source with quantum side information $B$, the
syndrome $FX^N$ of a Reed--Muller row code of limiting lower rate
greater than $H(X|B)$ permits recovery of $X^N$ from the syndrome
and $B^N$ with average error $\mathcal E_m$. The identity matrix
always gives exact recovery.
\end{corollary}
\begin{proof}
Use the symmetric channel with input $c$ and output $(c+X,B)$.
For uniform $c$ its Holevo information is $1-H(X|B)$ by the
chain rule. The kernel of $F$ is the dual Reed--Muller code
$C_{m,m-r-1}$, since products of monomials of total degree less
than $m$ have even evaluation weight and dimensions add to $N$.
For a uniform word $c$ in the kernel, $y=c+X^N$ is uniform on the
coset specified by $FX^N$, conditionally independent of the source
and its side register given this syndrome. Generate that $y$
locally and apply the word decoder, reading its classical input
register in the standard basis. Return $y+\widehat c$.
Theorem~\ref{t:block} gives the claim.
\end{proof}

Consider orthonormal input vectors with distinct binary labels $x$,
a probability law $P(x)$, and a channel isometry taking the vectors
to $\ket{\psi_x}_{BE}$. Labels may be strings. Write $F,J$ for
functions of the label, with $J$ taking values in $\F_2^j$.
Here $F$ denotes the classical information used by the decoder.
We record a quantitative form of the coherent private coding
argument~\cite{Dev}.

\begin{lemma}\label{l:coherent}
Suppose a measurement on $B$ given $F$ recovers $x$ with average
error at most $\eps$, and for some state $\zeta_{FE}$ classical on $F$,
\[
 \norm{\omega_{FJE}-U_j\otimes\zeta_{FE}}_1\le\eps .
\]
For sufficiently small $\eps$, a fixed value $f$ and a fixed binary
string $u$ give an unassisted code with entanglement infidelity
$O(\sqrt\eps)$ and at least $2^{j-1}$ labels. Its basis vectors are
\begin{equation}\label{e:enc}
 \ket{v_l}=\sum_{x:F(x)=f,\,J(x)=l}
   (-1)^{u\cdot x}\sqrt{P(x|f,l)}\ket{x}.
\end{equation}
If all fibers have positive mass for every possible $f$, all $2^j$
labels can be used.
\end{lemma}
\begin{proof}
Replace $\zeta_{FE}$ by the actual marginal at cost at most $\eps$.
Averaging over $f$ gives some positive-mass $f$ with conditional
error plus trace defect at most $3\eps$. Dropping $E$ shows that
missing labels have uniform probability at most $3\eps$. Keep all
positive labels for now. Replacing their law by uniform costs at
most $6\eps$ in $\ell_1$, including normalization on the retained set.
The new decoding error and the trace defect from a product with the
uniform retained label are $O(\eps)$ by the triangle inequality.
One may keep an arbitrary subset of size a power of two at least
$2^{j-1}$, at cost at most another factor two by restricting the
block sums. The vectors in~\eqref{e:enc} are orthonormal by their
disjoint supports.

Send half a maximally entangled state on the retained labels.
Implement the measurement $(M_z)$ coherently by
$\sum_z\ket z\otimes\sqrt{M_z}$. Compare its output with the
ideal vector obtained by simply appending $\ket x$ on the receiver
side to each term $\ket{\psi_x}$. For an individual $x$, squared
distance is $2-2\langle\sqrt{M_x}\rangle_{\psi_x}$, at most twice
the error since $\sqrt{M_x}\ge M_x$. Averaging squared distance of
the superpositions over uniform $u$ removes every cross term with
distinct labels $x$. Fix a phase string giving squared distance
$O(\eps)$. Tracing the ideal vector over the receiver including the
copy of $x$ gives exactly the classical label and environment
state just bounded. Thus the actual reference and environment are
within $O(\sqrt\eps)$ in trace norm of a product with maximally mixed
reference. The purification characterization of fidelity and the
trace distance bound on infidelity yield a recovery isometry on the
receiver, with an ancilla if needed. This proves the entanglement
claim.
\end{proof}

\begin{theorem}[Qubit input]\label{t:qubit}
For a channel $\mathcal N$ with a qubit input and a prescribed input
state $\xi$, any positive rate below
$I_c(\xi,\mathcal N)=S(\mathcal N(\xi))-S(\mathcal N^c(\xi))$
is achieved by~\eqref{e:enc} with two nested Reed--Muller matrices
and entanglement infidelity $\mathcal E_m$. Here $\mathcal N^c$
is the complementary channel. For $\xi=I/2$ these are CSS codes.
\end{theorem}
\begin{proof}
Label eigenvectors of $\xi$ by the bit $X$ with the eigenvalue
law. Conditioned on $X$, the joint state of receiver and environment
is pure. Thus $I_c=H(X|E)-H(X|B)$. Take the rows of $F$ up to a
rate just above $H(X|B)$ and extend them with rows $J$ up to a rate
just below $H(X|E)$, with fixed positive margins. Theorem~\ref{t:source}
and Corollary~\ref{c:reconcile} give both hypotheses of
Lemma~\ref{l:coherent}. Positive coherent information implies full
input support and row independence gives every label. The margins
can realize any stated limiting rate. For uniform input,
\eqref{e:enc} is the uniform signed superposition on each coset of
$\ker(F,J)$ in one translate of $\ker F$. Its $Z$ checks have rows
from $F$ and its $X$ checks have vectors from $\ker(F,J)$, with signs
specified by $f,u$.
\end{proof}

\section{Several binary levels}\label{s:chain}
In higher dimension, a binary label of an eigenvector can have
some levels where the receiver needs more check bits than can be
extracted privately. We show explicitly how to pay for these levels
using other blocks. This also specifies where a general coding
theorem enters the construction.

\begin{theorem}\label{t:general}
Let $\xi$ be an input state for a finite-dimensional memoryless
channel with $I_c>0$. For every $0<R<I_c$ there are unassisted
codes of rate at least $R$ for large $m$ with entanglement infidelity
$\mathcal E_m$. Their label constraints consist of binary
Reed--Muller transforms on a fixed number of length $2^m$ blocks,
row selections and pairwise additions of check bits across successive
blocks. Amplitudes are given by~\eqref{e:enc}. Initialization may
use a fixed pair of orthogonal inputs to a fixed tensor power of
the channel, on an arbitrarily small fraction of the channel uses.
\end{theorem}
\begin{proof}
Represent the eigenvector index by $h$ bits $X_1,\dots,X_h$ and
consider a block of $N$ independent indices. At level $i$ choose
two initial row segments $F_i,D_i$ of the same Reed--Muller
transform. The respective rates approach
\[
 \min\{1,H(X_i|BX_{<i})+\delta\},\qquad
 \max\{0,H(X_i|EX_{<i})-\delta\}.
\]
At the upper endpoint take all rows of the invertible transform
and recover the bits by inversion. At zero use the empty segment.
Given all $F_i$ values, the receiver recovers all indices with
error $\mathcal E_m$. To see this, implement the level measurements
coherently, controlled by the earlier decoded bits. Compare with
the vector appending the true label at each step in a purification
with a classical label copy in an inaccessible register. The norm
increment on the ideal previous vector is at most the square root
of twice the level error by the argument of Lemma~\ref{l:coherent}.
The triangle inequality over fixed $h$ bounds the total disturbance.
On the environment side the concatenation of $D_i$ values is within
$\mathcal E_m$ of uniform independent of $E^N$. Replace the last
level first using Theorem~\ref{t:source} conditioned on all earlier
bits, then compute their row values and repeat in reverse order.

Separate the row values into the common part $C$, the $F$-only
part $A$ of length $q$ and the $D$-only part $S$ of length $p$.
Here $F,D$ refer to the lists across levels. By the chain rule
\[
 (p-q)/N\ge I_c-2h\delta-o(1).
\]
Choose $\delta$ small so this exceeds $R$ with a fixed margin.
If $q=0$ use $C$ as decoder information and $S$ as label.
Otherwise write $S=(K,J')$ with $|K|=q$.

We first require a block providing $q$ private bits $K_0$ in addition
to its own decoder information $F_0$. For this step alone one may
invoke the ordinary direct quantum coding theorem~\cite{Dev}.
Positive coherent information gives a fixed finite inner isometry
of one qubit whose maximally mixed input has positive coherent
information after transmission. Indeed take a sufficiently accurate
isometric entanglement transmission code on a register of qubits,
retaining one logical
qubit and fixing the other logical inputs in a suitable basis state.
Averaging the fixed inputs gives the original reduced entanglement
test on that qubit with success at least the full fidelity. Some
choice succeeds at least as well. Entropy continuity on the recovered
qubit and data processing before recovery give positivity.
Apply the two syndrome choices of Theorem~\ref{t:qubit} to this
binary inner alphabet, before fixing any syndromes, on enough
independent length-$N$ blocks. A fixed number suffices since $q\le hN$.
The resulting $K_0$ is uniform up to $\mathcal E_m$ jointly with
$F_0$ and independent of the corresponding environment up to this
error. The receiver can reconstruct the initialization indices
given $F_0$.

Use $L$ independent ordinary blocks and form the decoder information
and message functions
\[
 \mathcal F=(F_0,(C_i,A_i+K_{i-1})_{i=1}^L),\qquad
 \mathcal J=(J'_i)_{i=1}^L ,
\]
where the subscript now denotes a block. Given $\mathcal F$ the
receiver first reconstructs the initialization indices, then proceeds
in order, subtracting the previous $K$ to get $A_i$. Measurements
on different blocks act on separate systems, so a union bound on
the first error gives $\mathcal E_m$ for fixed $L$.

For secrecy, replace $K_0$ by independent uniform bits jointly with
the previous decoder information and environment. Adding it to
$A_1$ and forgetting it gives a uniform string independent of the
entire first block, even when $A_1$ is correlated with $S_1$.
Now replace $(C_1,K_1,J'_1)$ by independent uniform bits relative to
that block's environment. Continue in this order. At each step the
old mask has disappeared before the next replacement, so no
independence of $S_i$ from $A_i$ is required. Contractivity and the
triangle inequality bound total trace defect by $\mathcal E_m$.
Apply Lemma~\ref{l:coherent} to all input indices at once. No
classical information has to be sent separately since $\mathcal F$
is fixed in the code. With initialization cost at most $c_0N$ uses,
rate is at least $(L(p-q)-1)/((L+c_0)N)$. Choose a sufficiently
large fixed $L$ to obtain the stated rate and initialization fraction.
\end{proof}

Applying Theorem~\ref{t:general} to an arbitrary fixed tensor power
and its chosen input gives every rate below regularized coherent
information, by first choosing the tensor power and dividing the
rate by its size. The auxiliary inner code above is an existence
input from the direct theorem. This last consequence describes
the allowed outer transforms. It gives no finite bound on the
tensor power needed to approximate quantum capacity.

\appendix
\section{Scope of formal verification}\label{sec:check}
The file \code{checks/Block.lean} uses Lean 4.36.0 with Mathlib's
finite Cauchy--Schwarz inequality, matrix trace and conjugate
transpose identities and algebraic tactics. In namespace \code{Block},
\code{weighted\_trace}, \code{ordered\_fourth} and \code{centered}
check the matrix identities in Lemma~\ref{l:low} over commutative
star rings. The first uses self-adjoint weights with the indicated
inverse identity, the second self-adjoint weights and the third the
inverse identity and a vanishing weighted trace.

\code{fourth\_step} proves the scalar inequality over the reals and
\code{fourth\_tensor} the induction step for finite nonnegative
weights given both smaller bounds. \code{mass} uses the two scalar
inequalities and a nonnegative square root of the risk.
\code{contract} iterates a nonnegative sequence bound assuming a
common nonnegative upper bound on the multipliers.
\code{grouping} distributes fixed matrix factors over a finite sum.
The operator inequalities, support estimates, information theory,
code properties, asymptotics and quantum transmission results rely
on the written proofs. Numerical tests on small systems are separate
from these formal checks.
\end{document}